\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,graphicx,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The price of choosing the next experiment},
pdfsubject={Adaptive learning of a recurrent system with restricted feedback}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\sph}{\mathbb S}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cost}{B_k}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The price of choosing the next experiment\par}
\vspace{.4em}
{\large A sharp feedback threshold for learning a recurrent system\par}
\vspace{.45em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
We construct a real, symmetric recurrent system in which the cost of uniform prediction changes from exponential to quadratic when the learner can choose its last experiment. A single matrix rule produces all measurements. The learner observes only a noisy scalar at the end of each word. On a cycle of odd length $k$ with two unknown coordinates per edge, the optimal cost in input vectors is $\Theta(k2^k)$ for fixed experiments and $\Theta(k^2)$ for two batches. Arbitrarily long measurements do not remove the gap. We then constrain the possible measurement schedules to a menu. We determine the exact exponential rate of the required budget for every fixed feedback rate, and the polynomial exponent inside the transition window. Polynomial cost first becomes possible with about $\tfrac k2\log_2(k/\log k)$ feedback bits. Below this threshold even exponentially many schedules can be insufficient. The proof combines a closed-walk expansion with a moment bound on the total information in one schedule. A matching design groups random long probes and chooses a group using short probes. The loss is simultaneous prediction on all words of length $k$. The same rates hold under arbitrary interactive feedback with the same bit cap. We give a deterministic selector for every fixed edge dimension and a finite 3,667-bit experiment on 1,023 edges. Beyond cycles we identify a weighted cost for independent cycle signs and show why a single amplifying triangle changes the conclusion.
\end{abstract}

\section{How much can a learner gain from choosing its inputs?}

A learner can ask many questions about a fixed unknown computation. The answer to one question may locate a new question that would be difficult to guess in advance. How costly is it to ignore that information? And if the learner can send only a short instruction to the device collecting the next data, how long must the instruction be?

We study these questions in one family where both the observation rule and the optimal cost can be written down. The state evolves by multiplication with a symmetric contraction linear in the current input. Everything visible to the learner is contained in one noisy trace per query. Two applications on an edge reveal the line of a hidden vector. Even perfect information about all these lines leaves an unknown sign around the cycle. A query that returns the sign with appreciable strength must align its input with the hidden vectors. Repeating the computation for longer cannot replace choosing that input.

\smallhead{A numerical instance.}
For a cycle of length 33 the experiment in Section~\ref{sec:test} uses 438,933 input vectors in two batches. In 10,000 independent trials it certified absolute error at most $0.20$ on \emph{every} length-33 word each time. At the same budget every fixed design has failure probability at least $0.4995$ under the same prior, by a Gaussian testing bound. A separate finite bound gives failure probability below $4.4\cdot10^{-7}$ for every teacher under the adaptive rule.

\subsection{Observation and target}

Let $k\ge5$ be odd and $r\ge2$ a fixed integer. A teacher consists of unit vectors $u_i\in\sph^{r-1}$ on the edges $i=(i,i+1)$ of a known cycle, with indices modulo $k$. Each input $x=(x_0,\ldots,x_{k-1})$ has blocks in $\R^r$ with $\sum_i\nm{x_i}^2\le1$. Define a $k$ by $k$ matrix whose only possibly nonzero entries are
\[
 M_u(x)_{i,i+1}=M_u(x)_{i+1,i}=\langle u_i,x_i\rangle .
\]
A nonempty word $X=(x^1,\ldots,x^\ell)$ costs $\ell$ input vectors. It returns
\[
 Y=f_u(X)+Z,\qquad f_u(X)=\tfrac12\tr\big(M_u(x^1)\cdots M_u(x^\ell)\big),
 \qquad Z\sim N(0,1).
\]
Noises are fresh and independent. The target for every teacher is
\begin{equation}
 \Pp\left\{\sup_{|X|=k}|\hat f(X)-f_u(X)|\le\eps\right\}\ge.99,
 \qquad \eps=1/5. \label{eq:goal}
\end{equation}
Learners and estimators may randomize. The budget is total input vectors in the worst case. We count data acquisition separately from computation. Individual training lengths are unrestricted. A fixed design chooses the whole schedule before seeing responses. An adaptive design may use every previous response.

The normalization matters. The trace is divided by two, the maximum rank of a single-edge input. We prove $|f_u|\le1$. For $\ell\ge2$ one can start with the matrix state $M_u(x^1)/\sqrt2$, right-multiply it by each intermediate matrix, and take its Frobenius inner product with $M_u(x^\ell)/\sqrt2$. The transition has dimension $k$ and a streaming implementation stores $k^2$ scalars, with $kr$ unknown weights and $O(kr+k^2)$ arithmetic per token. The cycle and the input partition are supplied.

\subsection{Feedback as a set of possible experiments}

Fix all the learner's external random bits before data collection. Suppose the set of complete query schedules possible as the observed labels vary has cardinality at most $A$. We call this a menu of size $A$. This applies the randomized description length of Dwork et al.~\cite[Definition 28]{dwork} to the schedule as a function of the response history. A schedule lists words in order, including repetitions and the stopping point. The estimator keeps all observations at full precision. A command of $b$ bits can select from $2^b$ schedules, and an interactive protocol with at most $b$ binary decisions and no other feedback to the measuring device also satisfies this constraint. We do not assume that every such menu admits an interactive implementation using $\lceil\log_2 A\rceil$ bits. Our upper bounds with feedback will use one index after a common first batch. Public randomness is free. Let $\cost(A)$ be the smallest budget in this model and $\cost(\infty)$ the unrestricted one. All logarithms are natural unless a base is indicated.

\begin{theorem}[Endpoints]\label{th:end}
For fixed $r$, as $k$ tends to infinity through odd integers,
\[
 \cost(1)=\Theta_r(k r^k),\qquad \cost(\infty)=\Theta_r(k^2).
\]
The upper bounds use only pairs and length-$k$ words. Two batches suffice for the adaptive upper bound. If training is restricted to odd lengths, even unrestricted adaptation requires $\Omega(k r^k)$.
\end{theorem}

For a uniform $U\in\sph^{r-1}$ put $T=U_1^2$. Define
\begin{equation}
 \psi(s)=-\log\E T^s
 =\log\frac{\sqrt\pi\,\Gamma(s+r/2)}{\Gamma(r/2)\Gamma(s+1/2)},\quad
 F_r(a)=\sup_{s\ge1}\frac{\psi(s)-a}{s}.\label{eq:rate}
\end{equation}
Write $m=(r-1)/2$, $c_r=\log(\sqrt\pi/\Gamma(r/2))$, and $D_r=(m/e)\exp(c_r/m)$. In particular $D_2=\pi/(2e)$.

\begin{theorem}[Fixed feedback rate]\label{th:exp}
For $\log A_k/k\to a\in[0,\infty)$,
\[
 \lim_{k\to\infty}\frac1k\log\cost(A_k)= F_r(a).
\]
The answer is $\log r-a$ up to $a=\psi(1)-\psi'(1)$. Above this point it equals $\psi'(s)$ at the unique $s>1$ with $\psi(s)-s\psi'(s)=a$.
\end{theorem}

\begin{theorem}[Polynomial transition]\label{th:crit}
Let $a_k=k^{-1}\log A_k$, and put $I_s=\psi(s)-s\psi'(s)$. Uniformly in $a_k\ge I_{\sqrt k}$,
\begin{equation}
 \cost(A_k)=\Theta_r\!\left(k^2+k\exp\{kD_r e^{-a_k/m}\}\right).
 \label{eq:threshold}
\end{equation}
In particular, if $a_k=m\log(k/\log k)+c+o(1)$ for a real constant $c$, then
\[
 \cost(A_k)=k^{\max\{2,\,1+D_r e^{-c/m}\}+o(1)}.
\]
A polynomial budget is possible exactly when $a_k\ge m\log(k/\log k)-O(1)$ for all sufficiently large odd $k$.
\end{theorem}

The last two upper bounds use one feedback message after the pair measurements. At low rates this message selects a group of laps. The learner knows which lap inside the group is useful, but specifying it to the measurement device would cost additional bits. Measuring the entire group is optimal on the exponential scale. At higher rates one selected lap suffices. Section~\ref{sec:rounds} compares arbitrary interaction with one message. Section~\ref{sec:det} gives a deterministic selector for every fixed $r$. Section~\ref{sec:charged} treats finite precision in the command, and Section~\ref{sec:graphs} examines unknown incidence and the role of contraction.
\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{rates.pdf}
\caption{The two scales for planar lines. Left, the optimal fixed-rate exponent changes from the grouped design to one selected lap, with matching slopes at $I_1$. Right, the polynomial exponent reaches two at $c=\frac12\log D_2$. These are theoretical curves, with natural logarithms.}
\label{fig:rates}
\end{figure}

\section{What can one experiment reveal?}

For a unit vector $v$ and $a_i=\langle u_i,x_i\rangle$,
\[
 |v^\top M_u(x)v|\le2\nm a\left(\sum_i v_i^2 v_{i+1}^2\right)^{1/2}\le1 .
\]
The second inequality is the triangle-free case of Motzkin--Straus~\cite{ms}. Maximize $\sum_i p_i p_{i+1}$ on the probability simplex choosing a maximizer of minimum support. If two nonadjacent entries are positive, move their mass to one of them without decreasing the objective, by linearity along that direction. The remaining support is a clique of size at most two, giving the bound $1/4$. Use $p_i=v_i^2$. Hence $M_u(x)$ is a contraction. Its Frobenius norm is at most $\sqrt2$, so the state implementation gives $|f_u(X)|\le1$. A single token has trace zero.

Write $b_{ji}=\nm{x_i^j}$, $v_{ji}=x_i^j/b_{ji}$ for nonzero blocks and take any unit vector otherwise. Set $z_{ji}=\langle u_i,v_{ji}\rangle$. Expand over closed walks $w$ with a designated start and successive edges $i_1,\ldots,i_\ell$,
\begin{equation}
 f_u(X)=\sum_w \omega_w g_w(u),\qquad
 \omega_w=\tfrac12\prod_j b_{j i_j},\qquad g_w(u)=\prod_j z_{j i_j}.
 \label{eq:walk}
\end{equation}
The weights are nonnegative, independent of the teacher, and sum to at most one by applying the preceding norm bound to nonnegative amplitudes $b_{ji}$.

At every vertex, the two incident traversal counts sum to an even number. Consequently every closed walk uses all edges with the same parity. Since $k$ is odd, an odd word traverses each edge an odd number of times in every contributing walk. It must have length at least $k$ to have nonzero response. An even word is unchanged by any edge sign flip. Every word is unchanged by an even number of flips. A length-$k$ closed walk traverses each edge exactly once.

Denote by $[i,v]$ a token supported on edge $i$ with value $v$. Direct multiplication gives
\begin{align}
 f_u([i,v],[i,w])&=\langle u_i,v\rangle\langle u_i,w\rangle,\\
 f_u(X(v))&=\tfrac12\prod_i\langle u_i,v_i\rangle,\quad
 X(v)=([0,v_0],\ldots,[k-1,v_{k-1}]).
 \label{eq:lap}
\end{align}
The latter word admits just one directed walk. We call it a lap. Pair measurements determine the line projectors $u_i u_i^\top$. A single noiseless lap aligned to these lines resolves the remaining sign.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[scale=.87,font=\small]
\foreach \off/\txt in {0/{Two steps},7.3/{Five steps}}{
\begin{scope}[xshift=\off cm]
\foreach \i in {0,...,4}{\coordinate (p\i) at ({90-72*\i}:1.4);}
\draw[line width=1pt,graytext!32] (p0)--(p1)--(p2)--(p3)--(p4)--cycle;
\ifdim\off pt=0pt
 \draw[pine,very thick,->,shorten >=4pt,shorten <=4pt] (p0) to[bend left=16] (p1);
 \draw[pine,very thick,->,shorten >=4pt,shorten <=4pt] (p1) to[bend left=16] (p0);
 \node[navy] at (1.37,1.45) {$u_0$};
 \node[navy] at (0,-2.25) {$\langle u_0,v\rangle\langle u_0,w\rangle$};
\else
 \foreach \i/\j in {0/1,1/2,2/3,3/4,4/0}{
 \draw[pine,very thick,->,shorten >=4pt,shorten <=4pt] (p\i)--(p\j);
 \node[navy] at ({54-72*\i}:1.63) {$u_{\i}$};}
 \node[navy] at (0,-2.25) {$\tfrac12\prod_i\langle u_i,v_i\rangle$};
\fi
\foreach \i in {0,...,4}{\fill[navy] (p\i) circle (2.9pt);}
\node[font=\bfseries\small,navy] at (0,2.08) {\txt};
\end{scope}}
\end{tikzpicture}
\caption{The same terminal observation measures a local line or a global sign. The pair uses one edge twice. Each token of the lap addresses its next edge in order. Both means are shown before noise.}
\end{figure}

\begin{lemma}[Uniform control]\label{le:angle}
Choose unit estimates $v_i$. If $\prod_i\langle u_i,v_i\rangle>0$ and $\delta_i=\arccos|\langle u_i,v_i\rangle|$, then
\[
 \sup_{|X|=k}|f_u(X)-f_v(X)|\le\left(\sum_i\delta_i^2\right)^{1/2}.
\]
\end{lemma}
\begin{proof}
Flip an even number of teacher signs so each correlation is nonnegative. In each walk, evaluate the difference of the two tensor products of the $k$ unit vectors against a unit product vector. Its squared norm is
$2(1-\prod_i\cos\delta_i)\le2\sum_i(1-\cos\delta_i)\le\sum_i\delta_i^2$.
Use the subprobability weights in \eqref{eq:walk}.
\end{proof}

\begin{lemma}[Moments at every depth]\label{le:mom}
Under independent uniform teacher directions, every fixed odd word and every $s\ge1$ satisfy
$\E |f_u(X)|^{2s}\le\exp(-k\psi(s))$.
\end{lemma}
\begin{proof}
In $|g_w|^{2s}$ retain one factor per edge and bound all others by one. Independence and rotation invariance give the stated product of moments, since $T$ has the beta law with parameters $1/2,m$ by normalizing a Gaussian vector. Apply convexity to \eqref{eq:walk} with unused weight on zero.
\end{proof}

\section{Lower bounds for every choice of experiments}

\subsection{The information in a menu}

Choose independent uniform reference directions $u_i$ and independently flip the first one with probability $1/2$. Give a tester the reference directions after acquisition. At $X(u)$ the two possible means are $\pm1/2$, so \eqref{eq:goal} would decide the flip with probability of error at most $.01$. The teacher has the same prior after the flip.

For a fixed schedule $S$ put $I_u(S)=\sum_{X\in S,\, |X|\ {\rm odd}} f_u(X)^2$, counting repetitions. For a fixed design the conditional Bayes error with the reference supplied is $\Phi(-\sqrt{I_u(S)})$, where $\Phi$ is the standard normal distribution function. This is the equal-prior Gaussian test of two mean vectors at distance $2\sqrt{I_u(S)}$. The function $x\mapsto\Phi(-\sqrt{x})$ is convex for $x\ge0$. At most $B/k$ words have nonzero odd response. Lemma~\ref{le:mom} and Jensen therefore give, for any fixed design of budget $B$,
\begin{equation}
 \Pp\{\text{uniform prediction fails}\}
 \ \ge\ \Phi\left(-\sqrt{B/(k r^k)}\right).
 \label{eq:fixed}
\end{equation}
The inequality is averaged over the uniform teacher. It allows randomized schedules.

Now consider interactive feedback. Conditional on a random seed the menu $\mathcal S$ is fixed. Pad stopped transcripts with parameter-free noise. By the chain rule for relative entropy, the divergence between the two experiments including the reference and seed is at most
\[
 2\E\max_{S\in\mathcal S} I_u(S).
\]
At a given past the policy uses the same next experiment in the two conditional laws, so its Gaussian divergence is twice the squared odd response or zero. The realized sum is bounded by the menu maximum even when selection depends on the noise. For $s\ge1$ the triangle inequality in $L^s$ and Lemma~\ref{le:mom} give
\[
 \nm{I_u(S)}_{L^s}\le (B/k)e^{-k\psi(s)/s},\qquad
 \E\max_S I_u(S)\le (B/k)\exp\big((\log A-k\psi(s))/s\big).
\]
The second inequality first holds conditional on the seed and hence also after averaging. Pinsker's inequality requires divergence at least $2(.98)^2$. Optimizing $s$ yields the finite bound
\begin{equation}
 \cost(A)\ge (.98)^2 k\exp\{k F_r(k^{-1}\log A)\}.\label{eq:menu}
\end{equation}

If only odd lengths are allowed, compare a transcript of pure noise to a true transcript, in that order, including the reference, seed and fair flip. Under pure noise the choices are independent of teacher directions. Relative entropy is then at most $B/(2kr^k)$ by the same chain rule. Under pure noise the flip success probability is $1/2$, so Pinsker gives an exponential lower bound even for unlimited feedback. The availability of short even experiments is essential to our construction.

\subsection{The cost of estimating the lines}

We show a quadratic lower bound already for directions in a fixed plane. Write $u_i=(\cos t_i,\sin t_i,0,\ldots,0)$. Differentiating a walk in \eqref{eq:walk}, using Cauchy--Schwarz on its $\ell$ terms and putting $q_j=z_{j i_j}^2$, gives
\[
 \nm{\nabla_t g_w}^2\le\ell\sum_j(1-q_j)\prod_{h\ne j} q_h\le\ell.
\]
The sum is the probability of exactly one failure for independent trials with success probabilities $q_j$. Repeated visits cause no problem since the first inequality treats the terms as vectors before adding. By convexity the same bound holds for $f_u$.

Take independent coordinates with density $h^{-1}\cos^2(\pi t/(2h))$ on $[-h,h]$, $h=20/\sqrt k$. The prior Fisher trace is $\pi^2 k^2/400$. Each conditional Gaussian likelihood adds at most its length to the expected squared score. Conditional scores have mean zero given the parameter and history, so cross terms vanish. For any estimator $\hat t$ in the cube, integration by parts against the joint density of parameters and data gives expected inner product $k$ between $\hat t-t$ and the joint score. The boundary density is zero. With the fixed seed and padded transcript as above, each likelihood derivative holds the realized past fixed. Cauchy--Schwarz gives
\begin{equation}
 \E\nm{\hat t-t}^2\ge k^2/(B+\pi^2k^2/400).
\end{equation}

Take a finite net of the cube so fine that a lap on the net attains true value at least $.499$ for each parameter. Choose the net point maximizing predicted response. On uniform success its true response is at least $.099$, so $\prod_i\cos(\hat t_i-t_i)\ge.198$. At large enough $k$, $2h<\pi/2$ and $\cos z\le e^{-z^2/2}$ throughout the difference interval. Thus squared error is at most $-2\log(.198)<3.25$. The maximum squared error on failure is $1600$. The mean is below $20$, contradicting the lower bound for $B\le .01 k^2$. The reduction uses simultaneous prediction because the selected test word depends on the transcript.

\section{Matching designs}

\subsection{Pairs and the two endpoints}

Use coordinate pairs on each edge to estimate every entry of $u_i u_i^\top$ by an average of $R$ noisy observations. Choose a nearest rank-one orthogonal projector, with a deterministically chosen unit representative $v_i$. Its Frobenius distance to the truth is at most twice the original estimation error. If $\delta_i$ is the angle between lines, the squared projector distance is $2\sin^2\delta_i$, so
\[
 \E\sum_i\delta_i^2\le \pi^2 k r^2/(2R).
\]
For any fixed small $\tau>0$ we can make $\nm\delta\le\tau$ with probability at least $.998$ at cost $O_{r,\tau}(k^2)$ by Markov's inequality. In what follows take $\tau\le.05$ and orient the true vectors temporarily toward the estimates. The unknown bit is whether this reorientation changes an odd number of signs.

An adaptive learner repeats $X(v)$ a constant number of times. On the angle event its absolute mean is at least $(1-\tau^2/2)/2$ by the product bound. With error below $.001$ a Gaussian sign test determines whether to flip one estimate. Lemma~\ref{le:angle} then proves the target. A fixed design measures all $r^k$ coordinate laps with a constant number of repeats each, independently of the pairs. After fitting $v$, contract the array of averages against $\otimes_i v_i$. Conditional on $v$, this scalar has the same mean and variance as averaging that many copies of $X(v)$, because the coefficient tensor has unit norm. This proves Theorem~\ref{th:end}.

\subsection{The geometry of a random lap}

Draw candidate laps $w=(w_0,\ldots,w_{k-1})$ with independent uniform directions, using fresh randomness independent of the pair stage. Conditional on the estimates, the independent variables
\[
 Z_i=-\log\langle v_i,w_i\rangle^2
\]
have the law of $Z=-\log T$. Small $\sum_i Z_i$ means a strong response. We will select only candidates with $\min_i|\langle v_i,w_i\rangle|\ge\eta$ for a fixed $\eta>0$. Take $\tau<\eta/2$. On the angle event, the temporary orientation guarantees every individual inner product with $w_i$ has the predicted sign. By the mean value theorem, the corresponding true sum of negative log squares differs from $\sum_i Z_i$ by at most
\begin{equation}
 (4/\eta)\sum_i\delta_i \le (4/\eta)\sqrt k\,\tau .
 \label{eq:rough}
\end{equation}
If $\sum_i Z_i=O(\log k)$, a better bound is $O_\eta(\tau\sqrt{\log k}+\tau^2)$. To see this, write $Z_i=-2\log\cos\theta_i$ using the acute line angle to $w_i$. The actual angle changes by at most $\delta_i$, the second derivative on the intervening interval is at most $8/\eta^2$, and the squared first derivative at $\theta_i$ is at most $4Z_i/\eta^2$. Apply Taylor's formula and Cauchy--Schwarz. Thus a sign test with a known upper bound $L$ on the true sum costs at most $\lceil C e^L\rceil$ repetitions, comparing the sign to the predicted one. Its error is below $.001$ for a numerical $C$ since the signal is at least $e^{-L/2}/2$.

Tilt the law of $Z$ by the density $\exp(-sZ+\psi(s))$ relative to its original law. The mean is $z_s=\psi'(s)$, the variance is $-\psi''(s)>0$, and the relative entropy is $I_s=\psi(s)-s z_s$. Thus $I_s$ is strictly increasing for $s>0$. Stirling's formula and the digamma and trigamma expansions for the gamma ratio in \eqref{eq:rate} give
\begin{equation}
 \psi(s)=m\log s+c_r+O_r(1/s),\quad z_s=m/s+O_r(s^{-2}),\quad
 -\psi''(s)=m/s^2+O_r(s^{-3}).
 \label{eq:stir}
\end{equation}
In particular $I_s\to\infty$. The derivative of $(\psi(s)-a)/s$ is $(a-I_s)/s^2$. This proves the optimizer statement of Theorem~\ref{th:exp}, and shows
\begin{equation}
 F_r(a)=(D_r+o(1))e^{-a/m}\quad(a\to\infty).
 \label{eq:large}
\end{equation}

\subsection{Grouping probes at any fixed feedback rate}

For fixed $s\ge1$ and $\gamma>0$ small, a candidate satisfies
\[
 k^{-1}\sum_i Z_i\le z_s+\gamma,\qquad \max_i Z_i\le-2\log\eta
\]
with probability at least $\exp[-k(I_s+\gamma)]$ for all large $k$, for some $\eta=\eta(s,\gamma)>0$. Indeed condition the tilted law on $Z\le-2\log\eta$. As $\eta$ decreases to zero, its mean approaches $z_s$ and its relative entropy to the original law approaches $I_s$. Under the conditioned product law the mean and average log density ratio concentrate within $\gamma/3$ of their expectations. Changing measure on this event gives the stated bound.

Prearrange $\lceil\exp(k(I_s+2\gamma))\rceil$ independent candidate laps by public randomness. Partition them as evenly as possible into at most $A_k$ groups. After obtaining the line estimates, select the group containing the first qualifying lap. If none qualify, use a default group and count a failure. The conditional failure probability tends to zero independently of the estimates. The measurement device repeats \emph{every} lap in that group $\lceil C\exp(k(z_s+2\gamma))\rceil$ times. The estimator knows which responses to use. Equation~\eqref{eq:rough} ensures the sign test succeeds with the required probability for large $k$.

The menu constraint holds for every fixed realization of the public randomness. The worst-case cost has upper exponential rate, on sending $\gamma$ to zero,
\[
 z_s+\max(0,I_s-a).
\]
For $a\le I_1$ use $s=1$ to obtain $\psi(1)-a=\log r-a$. For $a>I_1$, take $0<3\gamma<a-I_1$ and use $I_{s_\gamma}=a-3\gamma$. Then the candidate count is at most $A_k$ eventually. A single lap per group suffices, with limiting exponent $z_s$ at $I_s=a$ as $\gamma\downarrow0$. Together with \eqref{eq:menu} and continuity of $F_r$, this proves Theorem~\ref{th:exp}.

\subsection{An interpretation through rate-distortion theory}

Let $\mu$ be the uniform law on real lines in $\R^r$ and $R(D)$ its Shannon rate-distortion function for distortion $d(u,w)=-\log|\langle u,w\rangle|^2$ using unit representatives. This is the infimum mutual information $I(U;W)$ for $U\sim\mu$ and $\E d(U,W)\le D$. The following familiar symmetry argument is related to the compact group calculation in~\cite{har}. For fixed $w$, $\exp(\psi(s)-sd(u,w))$ integrates to one in $u$. Comparing the law of $U$ given $W$ to this tilted measure gives $I(U;W)\ge\psi(s)-sD$. Equality at $D=z_s$ follows by using this density jointly against $\mu\otimes\mu$. Both marginals are uniform by symmetry. Hence $R(z_s)=I_s$ and
\[
 F_r(a)=\inf_{D>0}\big\{D+[R(D)-a]_+\big\}.
\]
Indeed for $s\ge1$, $D+[R(D)-a]_+\ge D+(R(D)-a)/s\ge(\psi(s)-a)/s$. Equality holds at $z_s$ for the optimizing $s$. The first term is the log repetition cost per edge. The second accounts for the number of alternatives measured on a list, a device with a direct precedent in task encoding~\cite[Section VII]{bunte}. The converse \eqref{eq:menu} is needed because actual queries need not be lists of laps.

\subsection{A constant-factor bound in the polynomial window}

Write $a=a_k\ge I_{\sqrt k}$. From \eqref{eq:stir} the optimizer satisfies $s(a)=\exp((a-c_r+m)/m)(1+O_r(e^{-a/m}))$. Thus
\[
 F_r(a)=D_r e^{-a/m}+O_r(e^{-2a/m}).
\]
Multiplying the remainder by $k$ gives $O_r(1)$ throughout this range. Together with \eqref{eq:menu} and the quadratic lower bound this proves the lower half of \eqref{eq:threshold}.

Choose a large constant $C=C(r)$ and take $s$ solving $I_s=a-2C/\sqrt k$. Then $s\ge\sqrt k/2$ eventually. Under the tilted product law, the event
\[
 \left|\sum_i Z_i-kz_s\right|\le C\sqrt{k}/s,\qquad \max_i Z_i\le1
\]
has probability at least $1/2$ for large $k$. The first condition follows with high probability by \eqref{eq:stir} and Chebyshev. For the second, a union bound gives at most $k e^{-s+\psi(s)}=o(1)$ for exceeding one. On the event the log density ratio is at most $ka-C\sqrt k$. Among $A_k$ independent public candidate laps, the probability of no qualifying one is at most $\exp(-\tfrac12 e^{C\sqrt k})$. Select the first qualifying lap, using its index as the only feedback. For it,
\[
 \sum_i Z_i\le kF_r(a)+O_r(1),
\]
since $z_s=F_r(a-2C/\sqrt k)$ and $F_r'(b)=-1/s(b)$ with $s(b)\ge s$ on this interval.

To preserve constant factors we must control the effect of pair noise more carefully than by a worst-case angle sum. Fix the teacher, and condition on good pair estimates and all candidate absolute correlations with those estimates. Orient true and selected vectors temporarily toward $v_i$ and write
\[
 u_i=\cos\delta_i\,v_i+\sin\delta_i\,h_i,\qquad
 w_i=\cos\theta_i\,v_i+\sin\theta_i\,\xi_i .
\]
The unit transverse directions $\xi_i$ remain independent and uniform in their perpendicular spheres, including the two-point sphere when $r=2$, because selection uses only absolute correlations. The $h_i$ are fixed unit transverse vectors, arbitrary at $\delta_i=0$. Then
\[
 \langle u_i,w_i\rangle/\cos\theta_i=1+x_i,\quad
 x_i=\cos\delta_i-1+\sin\delta_i\tan\theta_i\langle h_i,\xi_i\rangle .
\]
Since $\delta_i\le\tau\le.05$ and $\tan\theta_i\le\sqrt{e-1}$, all $|x_i|<1/2$ and $\sum_i x_i^2=O(\tau^2)$. The sum of the centered terms has conditional variance at most $(e-1)\tau^2$. Except on an event of probability at most $.001$, it has absolute value bounded by a numerical constant. Using $\sum_i(1-\cos\delta_i)\le\tau^2/2$ and $-2\log(1+x)\le-2x+4x^2$ gives
\[
 -\sum_i\log|\langle u_i,w_i\rangle|^2\le kF_r(a)+O_r(1).
\]
Thus $\lceil C_r e^{kF_r(a)}\rceil$ repetitions suffice, also fixing this count for any default index on search failure. Comparing the measured sign with that predicted by the original line estimates recovers the required bit. Pair, search, perturbation and sign failures together have probability below $.01$. This proves \eqref{eq:threshold}.

Substitution gives the stated exponent. At $a=m\log(k/\log k)+m\log D_r$ up to integer rounding, the exact order is quadratic. Offsets tending to zero need not preserve this constant-factor conclusion. Monotonicity gives polynomial cost at higher rates. If $m\log(k/\log k)-a_k$ is unbounded above, a subsequence violates every polynomial bound by \eqref{eq:menu} and \eqref{eq:large}, or by positivity of $F_r$ at bounded rates. This proves Theorem~\ref{th:crit}.

\subsection{What additional rounds can buy}\label{sec:rounds}

Let $B_{\rm any}$ and $B_{\rm two}$ denote the optimum with arbitrary interaction or one command after a common first batch. There is a worst-case allowance of $b$ binary decisions, with no information through message timing, stopping or other channels. The device never sees uncharged labels. Put $M=2^b$, $a=(\log M)/k$.

\begin{corollary}\label{co:any}
Both budgets have the endpoint orders, fixed-rate exponent and constant-factor polynomial transition of Theorems~\ref{th:end}--\ref{th:crit} with $A=M$ and the corresponding unlimited endpoint.
\end{corollary}
\begin{proof}
Fix all external randomness. The binary decision tree has depth at most $b$, hence at most $M$ leaves. Each leaf specifies the entire schedule including its stopping point. The menu bounds apply even with adaptive choices. Every upper bound uses a single command following a common first batch, and therefore works in both models.
\end{proof}

This conclusion is at the stated scales. The supplement sharpens the comparison. For $a\ge I_{1+\gamma}$ with fixed $\gamma>0$ and $I_s=a$, it gives order
\[
 \Theta_{r,\gamma}\left(k^2+k^{1+1/(2s)}e^{k F_r(a)}\right)
\]
for both budgets. At $a\le I_1$ the remaining ratio is at most $O_r(\sqrt{1+\log M})$. Whether the budgets agree up to constants at all rates remains open. The tree argument alone gives neither equality at every finite budget nor a causal simulation of arbitrary menus.

\section{Selecting the experiment without enumerating the menu}

The menu in Theorem~\ref{th:crit} has superexponential cardinality. We give a construction attaining the exact polynomial exponent at $r=2$ with efficient selection in real arithmetic. The high-rate volume constant is familiar from vector quantization~\cite{zador}. What matters here is preserving it when only one selected experiment is measured.

\begin{proposition}\label{pr:efficient}
At $r=2$ the exponent in Theorem~\ref{th:crit} is attained using one fixed batch of pairs followed by a single selected lap repeated as needed. The encoder examines $k^{1+o(1)}$ candidate blocks of directions. It uses public randomness independent of the observations.
\end{proposition}
\begin{proof}
Write $L=\exp(a_k)$, so $L\sim e^c\sqrt{k/\log k}$. Each estimated line is an angle modulo $\pi$. Put $b=\lfloor\sqrt{\log k}\rfloor$. Partition coordinates into blocks of sizes $t=b$ or $b+1$, possible for large $k$ by distributing the remainder. For a block let $J=\lfloor L/t\rfloor$. Partition each angle circle into $J$ equal intervals. In one cell of side $\pi/J$ choose $t^t$ independent uniform points and replicate this pattern periodically in every cell. The number of possible block outputs is $(Jt)^t\le L^t$, so their product has size at most $A_k$. For each of the $t^t$ pattern points compute its nearest translated copy by coordinate rounding. Choose the nearest of these copies. Since $t^t=k^{o(1)}$, this proves the search cost.

Let $V_t=\pi^{t/2}/\Gamma(1+t/2)$ and set
\[
 R_t=\frac{\pi}{Jt}\left(\frac{3\log k}{V_t}\right)^{1/t}.
\]
For large $k$, $R_t$ is below half a cell side since $V_t^{-1/t}\sim\sqrt{t/(2\pi e)}$ and $(3\log k)^{1/t}\to1$. Conditional on any estimated directions, one pattern point has a translate within this radius with probability exactly $3\log k/t^t$ by volume on the cell torus. The probability of missing the ball is at most $k^{-3}$ per block. By a union bound the squared angular distance of the selected lap from the estimated lines is at most
\[
 \sum_{\text{blocks}} R_t^2
 \le (1+o(1))\,\frac{\pi}{2e}\frac{k}{L^2}
 =(D_2e^{-2c}+o(1))\log k
\]
with probability tending to one. Here $Jt/L\to1$ and the maximum individual rounding angle tends to zero.

On the pair-estimation event the true angles increase in Euclidean norm by at most $\tau$. No predicted inner product changes sign relative to the temporary orientation. For small angles, $-2\log\cos x=x^2+O(x^4)$. The sum of fourth powers of the rounding angles is $o(\log k)$ by their vanishing maximum, and estimation errors contribute $O(1)$ to the sum of fourth powers. By $(a+b)^4\le8(a^4+b^4)$ the same remainder bound holds after combining them. Hence $k^{D_2e^{-2c}+o(1)}$ repeats suffice. The repeat count can be fixed in advance from the radii and $\tau$, with an already indexed default lap on a failed search. The sign is applied to the original unrounded line estimates, a necessary distinction for this accuracy guarantee.
\end{proof}

\subsection{A deterministic selector in every fixed dimension}
\label{sec:det}
The exponent in Proposition~\ref{pr:efficient} can be attained without public randomness. This construction combines familiar finite-grid lattice coverings, projective charts and product quantization~\cite{lattice,chart,joint}. We give details because a torus quantizer used on a curved chart can otherwise omit a boundary or overspend the command.

\begin{theorem}\label{th:det}
For fixed $r\ge2$, let $d=r-1$, $a_k=m\log(k/\log k)+c+o(1)$ and $L=\exp(a_k/d)$. For every input of $k$ estimated lines there is a deterministic selector among at most $A_k$ laps with angular errors $\theta_i$ satisfying
\[
 \sum_i\theta_i^2\le \frac{k}{L^2}\left[D_r+O_r\left(\frac{(\log\log k)^3}{\log k}\right)\right],
 \qquad \max_i\theta_i=O_r(\sqrt{\log k}/L).
\]
Selection and reconstruction, including table construction, take $O_r(k)$ real operations with square roots, rounding, random access and $O_r(\log k)$-bit index words. This excludes serialization and the cost of collecting observations. The two-batch procedure attains the polynomial exponent of Theorem~\ref{th:crit}.
\end{theorem}
\begin{proof}
\smallhead{An addressable Euclidean covering.}
For growing dimension $D$, choose a prime $D^2\le q\le2D^2$ by Bertrand's postulate and trial division. Use the grid $\mathbb F_q^D/q$ on the unit torus with quotient Euclidean distance, identifying elements with their representatives. Put
\[
 G=q^D,\quad a=\lfloor D/2\rfloor,\quad b=\lceil\log_2(2\log_2 G)\rceil,\quad N=q^{a+b},\quad H=N^{1/D}.
\]
Take the smallest grid ball about zero containing at least $G/q^a$ points. To cover the grid by translates of the ball, begin with translation subspace zero. Iteratively add the span of the grid vector $z$ maximizing the newly covered fraction, breaking ties lexicographically. If the current union has fraction $p$, choose $x,z$ independently uniformly. The $q$ points $x-jz$ are pairwise independent. The number of hits has mean $qp$ and second moment $qp+q(q-1)p^2$. By Cauchy--Schwarz at least one choice of $z$ gives covered fraction at least $qp/(1+(q-1)p)$. The covered odds thus increase by factor at least $q$, reaching fraction $1/2$ within $a$ steps. Next, use only $j=0,1$ in the averaging argument. Each step at least squares the decay of the uncovered fraction, leaving at most $G2^{-2^b}<1$ points after $b$ further steps. The chosen subspace lifted by integer translations gives a lattice. Record one center for each grid address. The number of centers modulo one is at most $N$. Complete scans cost $G^2\operatorname{poly}(D)$ operations.

Write $V_D$ for the volume of the Euclidean unit ball. The continuous ball of radius $\rho=(q^{-a}/V_D)^{1/D}=\Theta(D^{-1/2})$ lies inside the injectivity radius eventually. Round it to grid cells of radius $\epsilon=\sqrt D/(2q)$. Since each has volume $1/G$, the chosen grid radius is at most $\rho+\epsilon$. Rounding any input and looking up its center, with nearest integer translates, costs displacement at most $\rho+2\epsilon$. Stirling gives
\[
 H^2(\rho+2\epsilon)^2\le\frac D{2\pi e}
 \left[1+O\left(\frac{\log^2 D}{D}\right)\right].
\]

\smallhead{Flattening the space of lines.}
Use the first coordinate of largest absolute value as pivot, normalize it to one, and write $u\in[-1,1]^d$ for the others. The metric tensor in this chart is
\[
 G(u)=\frac{I}{1+\|u\|^2}-\frac{uu^\top}{(1+\|u\|^2)^2},\qquad
 \sqrt{\det G(u)}=(1+\|u\|^2)^{-(d+1)/2}.
\]
Set $\ell=1/\lceil\log k\rceil$, $\eta=\ell^2$ and cut each chart into boxes of side $\ell$. At the center $u_0$ of each box factor $P^\top P=G(u_0)$ and flatten by $y=P(u-u_0)$. Keep cubes of side $\eta$ on a Cartesian grid whose centers $y_0$ satisfy $\|P^{-1} y_0\|_\infty\le\ell/2+C_d\eta$, for $C_d=(d+1)\sqrt d$. Indeed $\|P^{-1}\|_{\infty\to\infty}\le C_d$. This covers the box including its boundary, enlarging each original side by $O_d(\eta)$. With deterministic tie breaking the total count $M$ across charts satisfies
\[
 M\eta^d=V+O_r(\ell+\eta/\ell),\qquad V=\operatorname{Vol}(\mathbb{RP}^d)=\pi^{r/2}/\Gamma(r/2).
\]
The estimate follows by summing midpoint volumes and the enlargement bound. The chart interiors are disjoint. Direct arrays for admissible centers and inverse lookup require $O_r((\log k)^{2d})$ words and operations.

\smallhead{Combining the tables.}
Take $t_0=\lfloor\log k/(16d\log\log k)\rfloor$ and distribute the remainder to get blocks of $t=t_0$ or $t_0+1$ lines. For $D=dt$ build the two possible Euclidean tables once. Since $2D\log q\le(1/4+o(1))\log k$, their construction costs $k^{1/4+o(1)}$ operations. A base-$q$ grid address fits a single index word. Store the actual coordinates of each center for linear reconstruction.

In each chosen flattened cube subdivide each axis into
$J=\lfloor L/(H M^{1/d})\rfloor-2$ parts. Here $H=\Theta(D)$ and $M^{1/d}=O_r((\log k)^2)$, so $J$ tends to infinity. In units $\eta/J$ from the cube corners, a block lies in $[0,J]^D$. Use the Euclidean table on the fractional coordinates and store the center label and nearest translations in $\{-1,0,\ldots,J\}$ for each axis. Counting all choices gives $M^t N(J+2)^D\le L^{dt}$. Send the indices as a list of small words. For fixed integral bit lengths use $L2^{-1/(dt_0)}$ in $J$ to pay for rounding up one bit per block, an additional relative $O(1/t_0)$ distortion.

Decode in the same chart, including points that fall just outside the box. Along the straight path in chart coordinates the metric is at most $(1+O_r(\ell))P^\top P$, since both endpoints lie within $O_r(\ell)$ of $u_0$. The spherical length bounds the line angle. The sum of squared angles in one block is at most
\[
 (1+O_r(\ell))(\eta/J)^2(\rho+2\epsilon)^2
 \le\frac{D V^{2/d}}{2\pi e L^2}
 \left[1+O_r\left(\frac{\log^2 D}D+\ell+\frac1J\right)\right].
\]
Sum over blocks and use $dV^{2/d}/(2\pi e)=D_r$. The maximum angle is bounded by the square root of the block bound.

Finally the pair stage yields true angle errors of norm at most a fixed $\tau\le.05$ with probability at least $.999$. If $B,U$ denote the certified bounds on summed squared angle and maximum angle above, the true log attenuation is bounded by $(\sqrt B+\tau)^2+8(BU^2+\tau^4)$, using $-2\log\cos x\le x^2+x^4$ on $[0,.5]$. This is at most $D_r k/L^2+o(\log k)$. The known upper bound fixes the repetition count in advance. As in Proposition~\ref{pr:efficient}, a correct sign is applied to the original estimates. This proves the exponent.
\end{proof}
The tables are asymptotic, with potentially large constants. The $o(\log k)$ term in log attenuation need not stay bounded. Thus this selector alone does not give a constant-factor guarantee throughout \eqref{eq:threshold}.

\section{A finite test of uniform prediction}\label{sec:test}

In the plane write $u_i=(\cos\theta_i,\sin\theta_i)$. Query identical-token pairs on edge $i$ at directions $(1,0)$ and $(1,1)/\sqrt2$, each $R=100k$ times. Their means are $(1+\cos2\theta_i)/2$ and $(1+\sin2\theta_i)/2$. Double the empirical means and subtract one, then halve the polar angle of the resulting vector. Emit the corresponding lap 101 times. Flip the first estimate if the lap average is negative. Total cost is $400k^2+101k$.

\begin{proposition}[Finite guarantee]\label{pr:finite}
For every planar teacher, the probability that uniform error exceeds $1/5$ is at most
\[
 \Pr\{\chi_k^2\ge25k\sin^2(.4)\}+\Phi(-.49\sqrt{101}).
\]
At $k=33$ the bound is below $4.4\cdot10^{-7}$, while every fixed design at the same budget has failure probability above $.4995$ under the uniform prior.
\end{proposition}
\begin{proof}
After rotating out the true double angle the measured vector has law $(1,0)+(2/\sqrt R)G$ with $G$ standard bivariate Gaussian. For $0<t\le.2$, line error $\delta_i\ge t$ means that the vector lies outside the open cone of half-angle $2t$. The bounding lines have distance $\sin(2t)$ from the mean. A union bound and concavity of sine give
\[
 \Pr(\delta_i\ge t)\le 2\Phi(-\sqrt R\sin(2t)/2)
 \le 2\Phi(-\sqrt R\,t\sin(.4)/.4).
\]
Thus the independent truncated angles $\min(.2,\delta_i)$ are dominated by independent absolute standard normals times $.4/(\sqrt R\sin(.4))$, by quantile coupling. If $\nm\delta>.2$, the sum of truncated squares is at least $.04$. This gives the chi-square term. Otherwise the lap has absolute mean at least $(1-.2^2/2)/2=.49$. Its sign test gives the second term, and Lemma~\ref{le:angle} applies. At $k=33$ the chi-square Chernoff bound $\exp(-k(\alpha-1-\log\alpha)/2)$ with $\alpha=25\sin^2(.4)$ and the Gaussian Mills bound give the stated upper bound. Use \eqref{eq:fixed} for the lower bound.
\end{proof}

We simulated independent Gaussian sample means using seed 479121, with independent uniform teachers. The evaluator knows the teacher, which the learner does not. It checks the product sign and angle norm in Lemma~\ref{le:angle}. Passing certifies the entire continuum of test words for that trial. The design and sizes were specified before simulation. Proposition~\ref{pr:finite} was derived afterward and uses no simulated estimates.

\begin{table}[!htb]
\centering\small
\caption{Ten thousand trials per size. Angles are in radians. A miss means the sufficient certificate failed. The last column is a lower bound on failure for any fixed design at the same cost, rounded down.}
\medskip
\begin{tabular}{rrrrrrr}
\toprule
$k$&Inputs&Median $\nm\delta$&99th percentile&Sign errors&Misses&Fixed floor\\
\midrule
5&10,505&.0942&.1761&0&16&$2.68\cdot10^{-16}$\\
9&33,309&.0968&.1556&0&0&.00358\\
17&117,317&.0979&.1398&0&0&.40925\\
25&252,525&.0989&.1324&0&0&.49307\\
33&438,933&.0991&.1276&0&0&.49950\\
49&965,349&.0995&.1238&0&0&.49999\\
65&1,696,565&.0995&.1206&0&0&.49999998\\
\bottomrule
\end{tabular}
\end{table}

All 16 misses occurred at $k=5$ through angular error. Separately, 120 matrix calculations agreed with explicit closed-walk enumeration and the applicable parity, pair and lap formulas to within $5.6\cdot10^{-17}$. For $k=5$ a seven-point angular grid on each of the five circles integrates the squared response at lengths 5 and 7 up to arithmetic error. Each edge appears at most three times in a contributing walk, so the trigonometric degree per direction is at most six after squaring. The ordered coordinate lap gave mean square $1/128$. All six quadrature cases satisfied the moment bound. These simulations test the endpoints. They do not establish asymptotic rates for constrained menus.

\subsection{What happens at finite feedback rates?}

A separate screen tested the periodic random construction with limited feedback. It lost to simpler rounding at small block sizes. For instance at $k=1023$, $L=12$ the partition in Proposition~\ref{pr:efficient} has 510 blocks of size two and one block of size three. Each method has exactly $12^{1023}$ schedules and uses the same pair protocol. A staggered grid shifts the last coordinates in a block by half a step on odd rows of its first coordinate. Each structured grid uses public uniform shifts. For each trial we computed the actual log inverse lap energy $Z_*=-\log(4 f_u(X(w))^2)$ and the Gaussian probability of choosing the wrong sign. The table uses 512 trials and the same 13,171 repetitions for each method, chosen from the expected squared displacement of scalar rounding before measurement.

\begin{center}
\small
\begin{tabular}{lrrr}
\toprule
Selected lap&Mean $Z_*$&99th percentile&Mean sign error\\
\midrule
Independent scalar grid&5.862&6.239&.00144\\
Periodic random pattern&8.959&9.761&.25594\\
Staggered grid&5.683&6.040&.00057\\
\bottomrule
\end{tabular}
\end{center}

The random pattern increased $Z_*$ relative to scalar by $3.096$ (paired standard error $.016$). The staggered grid reduced it by $.179$ (standard error $.007$). For the random pattern, the simulation samples the nearest displacement using its distribution and verifies this shortcut against direct searches on 2,048 blocks per size. The shortcut is unavailable to an encoder that must output a valid index. The archive includes the finite geometry, all tested rates and a separate direct-encoding follow-up. These are sign errors at the selected repetition count, not total prediction failure rates.

\section{Uniform prediction with one finite command}\label{sec:charged}

The random pattern in Section~\ref{sec:test} illustrates a cost of controlling every block separately. We give a finite design that uses no external randomness, searches no table, and accounts for the effect of the noisy pilot on the selected experiment. We will exploit two facts. First, prediction at the circuit length has a sharper loss than the Euclidean angle bound suggests. Second, the pilot noise smooths the discrete shifts used to quantize the circuit.

\begin{theorem}\label{th:finite}
In the planar model with $k=1023$, two batches and one $3667$-bit command suffice at a cost of $23{,}365{,}576$ input vectors. The rule is deterministic given the observations. For every teacher the probability of simultaneous error exceeding $1/5$ is below $.0085$.
\end{theorem}
The costs concern measurement alone, with real arithmetic as in the original model. We make no optimality claim about this finite budget.

\subsection{The exact loss at one circuit}

\begin{lemma}\label{le:tangent}
For every odd $k\ge5$ and $r\ge2$,
\[
 \sup_{|X|=k}|f_u(X)-f_v(X)|=\tfrac12\|\otimes_i u_i-\otimes_i v_i\|_{\rm inj},
\]
where the injective norm maximizes absolute pairing with products of unit vectors. Suppose $\prod_i\langle u_i,v_i\rangle>0$, and set $a_i=\arccos|\langle u_i,v_i\rangle|$, $T=\max_i a_i$, $A^2=\sum_i a_i^2$. Then
\begin{equation}\label{eq:tangent}
 4\sup_{|X|=k}|f_u(X)-f_v(X)|^2\le\max\{2T^2,(A^2+2T^2)/e\}.
\end{equation}
\end{lemma}
\begin{proof}
Every contributing closed walk is a lap, traversing each edge once in cyclic or reverse order. Each ordered pair of consecutive edges determines the walk. Thus summing $\|x^1_{i_1}\|^2\|x^2_{i_2}\|^2$ over the walks gives at most one by the two token norm bounds. The same holds for positions three and four. Drop the remaining amplitudes and apply Cauchy--Schwarz. The resulting sum of amplitude products is at most one before the trace factor $1/2$. Conversely a single lap realizes any product pairing.

After an even number of sign flips all local correlations are positive. Interpolate each pair on a great circle at speed $a_i$ for one unit of time. For a fixed product test the absolute derivative is at most
\[
 \sum_i a_i\sin y_i\prod_{j\ne i}\cos y_j,\qquad 0\le y_i\le\pi/2,
\]
using the absolute local correlations as cosines and orthogonality of each tangent. This is the maximal product overlap problem for a generalized W state~\cite{wstate}. At a vanishing cosine the expression is at most $T$. Drop zero coefficients whose cosines may be set to one. If any coefficients remain and all cosines are positive, the one-sided derivative precludes $y_i=0$ at a maximizer. Set $s_i=\tan y_i$, $W=\sum_i a_i s_i$, $b_i=s_i^2/(1+s_i^2)$. Stationarity gives $a_i=W s_i/(1+s_i^2)$, so $\sum b_i=1$, $A^2=W^2(1-\sum b_i^2)$. The squared maximum is $W^2\prod(1-b_i)$. If $b_i\ge1/2$ this is at most $2a_i^2$. Otherwise $W^2\sum b_i^2\le2T^2\sum b_i=2T^2$ and $\prod(1-b_i)\le1/e$. Integrate along the path. The all-zero case is immediate.
\end{proof}

\subsection{A schedule with pairwise independent shifts}

Measure each of the two doubled-angle probes from Section~\ref{sec:test} $R=2960$ times per edge. Let $\hat\theta$ be the half polar angle of the transformed averages. The signed errors $\delta=\hat\theta-\theta\bmod\pi$, in the principal interval, independently follow half the argument of $(1,0)+(2/\sqrt R)G$ with $G$ standard bivariate normal. Group 128 extra readings of one fixed two-token probe into 64 disjoint pairs and compare the two values in each pair. This yields 64 fair bits independent of the pilot. Let $a,b$ be the resulting words of four bytes each. For $j=0,\ldots,127$ take $s_j=a+jb$ bytewise in the field of order 256 with polynomial $X^8+X^4+X^3+X^2+1$, using distinct field elements for j. Each pair of words is jointly uniform by invertibility of the two linear equations in each byte.

Use 127 blocks of eight lines and seven scalar lines. Write $p=16$. Each of the first 127 words defines a shift $U$ by dividing its eight base-16 digits by 16, moving the high bit of the first digit to the units position, so $U_1=(d_1\bmod8)/16+\lfloor d_1/8\rfloor$. These are uniform representatives of $(p^{-1}\mathbb Z^8)/E_8$, with
\[
 E_8=D_8\cup(D_8+\mathbf1/2),\qquad
 D_8=\{z\in\mathbb Z^8:\textstyle\sum z_i\ \text{even}\}.
\]
Indeed no difference is half-integral in every coordinate, and an integer difference can only be an odd change in coordinate one or zero. The count $p^8$ proves completeness. The last seven digits of the last word, divided by 16, are independent scalar shifts. All 134 block shifts are pairwise independent.

For a vector block put $h=132$ and let $Q$ be block diagonal with two copies of the left matrix below. The right matrix is a triangular basis for the same column lattice.
\[
 \begin{pmatrix}8&-8&-2&0\\8&8&0&2\\2&0&8&-8\\0&-2&8&8\end{pmatrix}
 \qquad
 \begin{pmatrix}66&0&8&8\\0&66&8&58\\0&0&2&0\\0&0&0&2\end{pmatrix}.
\]
The columns of $Q$ lie in $D_8$, $Q^TQ=hI$, and multiplication by $Q^T/h$ verifies membership of the triangular columns. The absolute determinants agree. Quantize $Q\hat\theta/\pi-U$ to a nearest point $\lambda$ of $E_8$. Decode $\pi Q^T(\lambda+U)/h$ modulo $\pi$. For a scalar block use $h=121,Q=11$, lattice $\mathbb Z$ and the same rule. Ties have probability zero.

In each coset round independently, repairing an odd sum by changing the coordinate with largest absolute residual toward the other nearest integer~\cite{decode}. Take the closer coset. In at least one coset the absolute residuals $r_i$ before repair sum to at most two since switching replaces each by $1/2-r_i$. The squared cost there is at most $\sum r_i^2+1-2\max r_i\le1$. The angular quantization error $e$ thus has norm at most $\pi/\sqrt{132}$ in a vector block and $\pi/22$ in a scalar block.

Send the 64 bits and the quotient labels for $\lambda$ modulo $Q\mathbb Z^d$ as a single mixed-radix index, with $d$ the block dimension. Reduce the integer portion of the selected vector by triangular columns in reverse order. The first reduced digit's low bit is determined by total parity. Use that bit for the coset instead. Thus the vector block contributes exactly $132^4$ possibilities. The capacity is
\[
 2^{64}132^{508}11^7<2^{3667}<12^{1023}.
\]
Repeat the decoded lap $S=11000$ times. If the observed sign disagrees with the sign predicted on that lap by the \emph{unrounded} pilot, flip one pilot vector. Output the resulting unrounded model. The worst-case cost is $4kR+256+kS$.

\subsection{Pilot tails and change of measure}

Write $t=.103,\ \tau=.641,\ v=1/R,\ w=v(2t/\sin(2t))^2$. Call the pilot good if $\max_i |\delta_i|\le t$, $\|\delta\|\le\tau$. This suffices in \eqref{eq:tangent} once the orientation is right. The cone bound of Section~\ref{sec:test} dominates the truncated absolute errors by $|N(0,w)|$ independently. With $\alpha=\tau^2/(kw)>1$, a union bound gives bad-pilot probability at most
\[
 2k\Phi(-\sqrt R\sin(2t)/2)+
 \frac{\exp[-k(\alpha-1-\log\alpha)/2]}{(\alpha-1)\sqrt{\pi k}}<.00015.
\]
The second term follows by the lower Stirling bound in the chi-squared integral after rescaling by $k$ and using $1/x\le(1-1/x)/(\alpha-1)$ for $x\ge\alpha$.

For one block let $f$ be the subdensity of the signed pilot errors restricted to $[-t,t]^d$ and $g_z$ the centered Gaussian density with covariance $z I_d$. We claim
\begin{equation}\label{eq:transfer}
 \int(f/g_v-1)^2g_v<.00018,\qquad f\le(\sqrt{w/v}+10^{-100})^d g_w.
\end{equation}
Indeed radial integration of the bivariate pilot gives the one-dimensional density on this interval, a projected normal calculation~\cite{projected},
\[
 \sqrt{R/(2\pi)}\cos(2x)\exp(-R\sin^2(2x)/8)
 \Phi(\sqrt R\cos(2x)/2)+\pi^{-1}\exp(-R/8).
\]
Sine concavity gives the second inequality, bounding the last term relative to the minimum Gaussian density on the interval. In the ratio to $g_v$ the leading exponential becomes $\exp(L)$ with $0\le L\le(2/3)Rx^4$ by $\sin y\ge y-y^3/6$ on $[0,2t]$. The absolute ratio error is at most $2x^2+.85Rx^4+10^{-100}$ by $(2/3)\exp((2/3)Rt^4)<.85$ and the Gaussian tail bound. Outside the interval the error is one. Therefore the marginal squared integral is at most
\[
 \left((2\sqrt3+.85\sqrt{105})/R+10^{-100}\right)^2+2\Phi(-t\sqrt R)<.000020.
\]
The marginal lost mass is below $10^{-7}$ by the cone bound. Using $\int f_1^2/g_v\le1+.000020$ in one dimension bounds the product integral by $(1+.000020)^d-1+2d\,10^{-7}$.

\subsection{Discrete shifts and the cross term}

Write $c=\pi^2/h$. At a point $y$ modulo the block lattice let $F(y)$ be squared distance to the nearest lattice point. Under uniform Haar measure write $\mu=\E F$, $V\ge\operatorname{Var}F$. Use $(929/1620,.0218)$ for $E_8$ and $(1/12,1/180)$ for a scalar. The $E_8$ moment is the classical Conway--Sloane value~\cite{moment}. To bound its variance, the probability of squared distance below $x$ is at most $\pi^4 x^4/24$ by integrating the number of lattice points in the ball. Thus $F$ stochastically dominates $r_0 U_0^{1/4}$ with $r_0=(24/\pi^4)^{1/4}$ and $U_0$ uniform on $[0,1]$. Applying the decreasing function $(1-x)^2$ on $[0,1]$ bounds the variance by $1-8r_0/5+2r_0^2/3-(1-\mu)^2<.0218$.

Temporarily replace the block error by $D\sim N(0,zI_d)$ for $z=v$ or $w$, independent of the discrete shift. Put $Y=Q(\theta+D)/\pi-U$ modulo the lattice and let $e(Y)$ be the decoded angular residual relative to the noisy pilot. Then $\|e\|^2=cF(Y)$. The laws of $Y$ weighted respectively by $1,D,DD^T$ have densities relative to Haar differing uniformly from $1,0,zI$ by at most $\eta,\sqrt z\eta,z\eta$ in scalar, Euclidean and operator norms, where $\eta=.00002$.

Indeed a dual character survives discrete shift averaging only at frequencies $pn$ for integral $n$, since the shift is uniform on the fine grid modulo the lattice. For a surviving nonzero character differentiate the Gaussian characteristic function. Apart from phase, the Fourier coefficients are
\[
 e^{-a},\quad \pm i\sqrt z\,b e^{-a},\quad z(I-bb^T)e^{-a},
 \qquad b=2p\sqrt z\,Q^T n,\quad a=\|b\|^2/2\ge20\|n\|^2.
\]
After normalization all are bounded by $(1+2a)e^{-a}\le e^{-3a/4}$. The nonconstant sum is bounded by $(1+2e^{-15}/(1-e^{-15}))^8-1<\eta$, proving the assertion also for nonsmooth bounded tests. The quantization residual need not be independent of $D$.

Define $H=\|D+e(Y)\|^2$ and $m_z=c\mu+dz$. The density bounds give
\begin{align*}
 |\E H-m_z|&\le\eta(c+2\sqrt{zc})<.000002,\\
 \E(H-m_z)^2&\le B_z=\left(c\sqrt{V(1+\eta)}+2\sqrt{zc\mu(1+\eta)}+z\sqrt{2d}\right)^2.
\end{align*}
Use the triangle inequality in mean square for $c(F-\mu),2D^Te,\|D\|^2-dz$. The middle term uses the matrix density and its operator norm bound.

Return to the true pilot errors. For each block set $H_j=\|\delta+e\|^2$ if all its coordinates lie within $t$ and set $H_j=m_v$ on a block failure, solely for this analysis. Equation~\eqref{eq:transfer}, Cauchy--Schwarz and the preceding moments yield
\begin{align*}
 \E H_j&\le m_v+.000002+\sqrt{.00018 B_v},\\
 \operatorname{Var}H_j&\le(\sqrt{w/v}+10^{-100})^d
 (\sqrt{B_w}+d(w-v))^2 .
\end{align*}
Indeed $\E H_j-m_v$ is the integral of $H-m_v$ against $f$ and the discrete shift law. Bound the variance by the second moment around $m_v$. The block variables are pairwise independent before conditioning on pilot success. For $H_*=\sum_j H_j$ the bounds give mean below $5.875$ and variance below $.056$.

\subsection{Sign and simultaneous prediction}

\begin{proof}[Conclusion of Theorem~\ref{th:finite}]
On a good pilot orient each true line and each decoded direction toward the pilot. Their mutual angles have absolute values at most $u=\pi/\sqrt{132}+t<.377$. The signs of the projections are thus correctly predicted up to the global orientation. For $|x|\le u$,
$-2\log\cos x\le x^2+.19x^4$
by integrating the second derivative of the remainder $2\tan^2 x$ and using $(\tan u/u)^2/6<.19$. Hence the true log inverse squared attenuation is at most $C H_*$ with $C=1+.19u^2$.

Set $q(y)=\Phi(-\sqrt S\exp(-y/2)/2)$. Conditional on a good pilot and the shifts the sign error is at most $q(C H_*)$, since the absolute lap mean is half the product of the cosines. By \eqref{eq:tangent} the total simultaneous failure probability is at most the bad-pilot probability plus the unconditional $\E q(C H_*)$. For $x=\sqrt S e^{-y/2}/2$ and $\phi$ the standard normal density, $q''(y)=x(x^2-1)\phi(x)/4\le.084$, with maximum at $x=\sqrt{2+\sqrt3}$. Taylor expansion at the unconditional mean, monotonicity and the Gaussian Mills bound give
\[
 \Pp(\text{failure})\le .00015+q(5.875 C)+.042 C^2(.056)<.0085.
\]
The result is uniform over teachers, with probability over Gaussian labels.
\end{proof}

\subsection{What shifts protect against}\label{sec:emp}
We simulated $1024$ independent pilots per population at the exact budget of Theorem~\ref{th:finite}. We used seed 1902519, Gaussian sufficient statistics, actual independent spare comparisons and a common standardized final sign noise across methods. All $5120$ charged commands decoded successfully. We computed conditional sign error analytically and counted realized sign errors separately. We also counted misses of \eqref{eq:tangent} or incorrect signs, a sufficient test for simultaneous prediction.

The same $h=132$ code was tested with a single 32-bit shift reused across blocks, no shifts, and independent continuous public translations. A nearly full-rate unshifted $E_8$ code used two blocks with $h=136$ and the rest with $h=144$, then seven scalar 12-level digits. Its first blocks use four copies of the two-dimensional map with rows $(10,-6)$ and $(6,10)$, and the remaining blocks use $12I$. The scalar grid has four 11-level and 1019 12-level digits. The staggered grid has 511 two-dimensional 12-level pairs and an eight-level scalar. Each fits 3667 bits. All methods receive the same pilot, spare and sign budgets. The public comparator additionally uses free external randomness.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{risks.pdf}
\caption{A small change in the teacher can reverse the method ranking. Points show mean conditional sign risk with bars of 1.96 standard errors. Values below $10^{-5}$ are plotted at that floor. Dotted line at $.01$. Holes place each block at $Q^\top e_1/h$ in turns and the scalars at half a step for the indicated layout.}
\label{fig:risk}
\end{figure}

\begin{center}
\small
\begin{tabular}{lrrr}
\toprule
Uniform teachers & Mean $Z_*$ & Mean sign risk & Sign errors\\
\midrule
Charged shifts & 5.857 & .002895 & 3\\
Common shift & 5.855 & .002857 & 3\\
Unshifted $h=132$ & 5.847 & .002783 & 1\\
Nearly full $E_8$ & 5.394 & .000270 & 0\\
Scalar & 6.206 & .010371 & 9\\
Staggered & 6.022 & .005625 & 6\\
Public shifts & 5.851 & .002811 & 3\\
\bottomrule
\end{tabular}
\end{center}
On uniform teachers the nearly full lattice beat the charged code by $.002624$ in mean sign risk (paired standard error $.0000555$). On its own repeated holes the same lattice gave $.27351$ against $.00275$ for the charged rule. Conversely the charged rule lost at zero angles to unshifted grids. The common shift gave $.02905$ at zero, despite matching the charged rule closely under uniform teachers. The charged rule had 3, 2, 6, 3 and 6 realized errors in the populations of Figure~\ref{fig:risk}, respectively, with no further certificate misses. These tests illustrate, separately from the worst-teacher proof, why a small mean squared distortion need not give a robust sign decision.

The periodic stagger is a shear of the square grid, distinct from both the rotated square $D_2^*$ and the equilateral triangular lattice. For an unshifted $E_8$ block the uniform squared moment per dimension is $929/12960$. At 12 levels in each coordinate the 127 blocks and seven scalars would have mean pilot distortion $(127\cdot929/1620+7/12)\pi^2/144\simeq5.032$ before curvature and noise. That full menu needs the ceiling of $1023\log_2 12$ bits. Radius bounds for the random pattern require large blocks and cannot be substituted for its measured finite energy.

\section{What survives when the graph is unknown?}\label{sec:graphs}

Replace the cycle by a finite simple undirected graph $G$ with $M$ persistent, addressable edge channels. The endpoints of each channel may be unknown. Write $S_e$ for the symmetric adjacency matrix of the single edge $e$. Keep the token norm, terminal Gaussian noise, trace normalization and token cost. For the statistical comparison in this section the target is simultaneous error at most $1/5$ on \emph{all} lengths through $H\ge4$, with probability at least $.99$. This stronger horizon target detects even words on bipartite graphs, whose odd traces all vanish. With no horizon, even a single edge gives an impossibility. Repeating one teacher's aligned token an even number of times gives response one there and a response tending to zero for any other line. The uncountably many disjoint success events cannot all have positive probability under finite padded transcripts dominated by one common Gaussian law including the seed.

\subsection{Reconstructing incidence and signs}
Noiseless pair probes determine each line projector. For any simple cycle, the lap in cyclic order admits precisely one closed walk, also on even cycles. Its signed response has no backtracking term. Thus the signs around a cycle basis are identifiable relative to the fitted lines. The sign product around a cycle is its binary holonomy. A difference of two edge sign assignments invisible on the basis is a vertex switching, as one sees by propagating signs along a spanning forest. Switching conjugates every matrix by the same diagonal matrix and preserves every trace~\cite{zas}.

For distinct channels $e,f$, query $e,f,f,e$ with respective unit directions $v,w$. The mean is $\tfrac12\langle u_e,v\rangle^2\langle u_f,w\rangle^2$ when incident and zero otherwise. A single orthogonal direction could hide incidence. Summing over both coordinate bases gives exactly $1/2$ at incidence. For three distinct channels the three-token coefficient tensor has Frobenius norm $1/2$ on a triangle and zero otherwise. These tests recover the graph up to isolated vertices. For each edge $e$, two of its neighbors share the same endpoint of $e$ precisely when adjacent to each other and not forming a triangle with $e$. Each resulting nonempty class together with $e$ specifies a star. Identify duplicate stars and add private degree-one endpoints as needed. This argument preserves the correspondence of labelled edges even when a permutation of a line graph exchanges stars and triangles.

\subsection{A cost for every independent cycle}
For the next result impose
\begin{equation}\label{eq:contractgraph}
 \left\|\sum_e\|x_e\| S_e\right\|_{\op}\le1.
\end{equation}
This is automatic on triangle-free graphs by the argument preceding \eqref{eq:walk}. On other graphs it is an additional condition on every training and test token. Single-edge tokens always satisfy it. The walk weights again sum to at most one.

Greedily select independent simple cycles over $\mathbb F_2$ in nondecreasing length through $H$, with lengths $d_1\le\cdots\le d_q$. Equivalently use a minimum cycle basis in increasing order and take this prefix~\cite{horton}. When $H\ge|V(G)|$, the largest selected length is the cycle sparsity of a cyclic graph. This invariant already governs learning from determinantal moments~\cite{urschel,brunel}. Here the independent lengths enter jointly through the menu. Let $Y_d$ sum $d$ independent copies of $-\log U_1^2$ for $U$ uniform on $\sph^{r-1}$. Define $\lambda_d(A)>1$ by
\[
 \E(\lambda_d(A)e^{-Y_d}-1)_+=1/A .
\]
The left side increases continuously and strictly from zero to infinity for $\lambda>1$. Coupling the sums shows $\lambda_d(A)$ is nondecreasing in $d$. Also $r^d\le\lambda_d(1)\le2r^d$ by comparison with the untruncated mean, and $\lambda_d(A)\ge\exp[d F_r((\log A)/d)]$ by $(x-1)_+\le x^s$ for $s\ge1$.

\begin{theorem}\label{th:graph}
Assume \eqref{eq:contractgraph}. For a known graph any menu of $A$ schedules requires
\[
 B\ge c(r)\left(MH\log(2M)+\sum_{i=1}^q d_i\lambda_{d_i}(A)\right).
\]
With unrestricted feedback the optimum is $\Theta_r(MH\log(2M))$, attained in two batches. With unknown endpoints, two batches suffice at cost $O_r((M^2+MH)\log(2M))$ on triangle-free graphs, or $O_r((M^3+MH)\log(2M))$ using the triangle tests as well.
\end{theorem}

\begin{proof}
\smallhead{Lines.}
Let $h$ be the largest even integer at most $H$. On each edge offer two directions in a plane at angle $2/\sqrt h$. A length-$h$ repetition aligned to the first has means one and at most $e^{-2}$, so all $M$ bits of the teacher $b$ are decoded on success. In a walk with $h_e$ visits to $e$, the squared derivative in its angle is at most $h_e$, by the exactly-one-failure argument in Section~3. Integrate separately along each flip and apply Jensen's inequality with the walk weights. For a word of length $l$ and $b^e$ differing at edge $e$,
\[
 \sum_e |f_b(X)-f_{b^e}(X)|^2\le4l/h.
\]
The Gaussian chain rule gives $\sum_e D(P_b\Vert P_{b^e})\le2B/h$. Binary data processing on the event of outputting $b$ bounds each term below by $.99\log(1/P_{b^e}(\hat b=b))-\log2$. Averaged over uniform $b,e$ the cross error is at most $.01/M$ since the neighboring wrong outputs are disjoint. Jensen gives the line term.

\smallhead{Cycle signs.}
Complete the selected basis to the full cycle space. Draw independent uniform reference vectors, then flip edge signs so the first $q$ basis products are independent fair bits and the other basis products positive. Such relative assignments exist by full row rank. Give the reference to a tester after acquisition. On success the aligned basis laps recover all $q$ bits at once.

The parity subgraph of each closed walk $w$ splits into simple cycles. Expand it in the completed basis. Write $j(w)$ for the largest index with nonzero coefficient, capped at $q$, or zero for the empty expansion. For $j(w)>0$ the walk visits at least $d_{j(w)}$ distinct edges. Otherwise every component cycle would be shorter and the greedy span property would give an earlier expansion. A coefficient outside the prefix requires more than $H$ edges.

Given the reference, independent random seed and first $i-1$ bits, the remaining bits have conditional mutual information with the transcript at least $c(q-i+1)$ by Fano's inequality, averaged over the conditioning. To bound it above, compare with the same policy using Gaussian means with terms of index at least $i$ removed. This comparison law depends only on the conditioning. Divergence to it bounds the mutual information by the chain rule through the mixture. Applying Gaussian divergence and Jensen yields
\[
 c(q-i+1)\le\tfrac12\E\sum_{\rm words}\sum_{w:j(w)\ge i}\omega_w\,g_w(u)^2 .
\]
Squaring removes the hidden signs. Multiply by $a_i-a_{i-1}$ with $a_i=d_i\lambda_{d_i}(A)$ and $a_0=0$, then sum. The left side becomes $c\sum_i a_i$. For a fixed schedule $S$ the total weighted sum on the right before the factor $1/2$, divided by $B$, is bounded by a mixture of scores $\lambda_{d_j}(A)e^{-Y_{d_j}}$ and zero. Indeed keep one projection on each of $d_j$ distinct edges in a walk of index $j$ and use weights $\omega_w d_j/B$ summing to at most one. These weights are independent of the reference. For this normalized sum $D_S$, Jensen yields $\E(D_S-1)_+\le1/A$ and hence $\E\max_S D_S\le2$. This controls the selected schedule without assuming it independent of the teacher.

\smallhead{Construction.}
Repeat each coordinate pair $C_r H\log(2M)$ times per line. A Gaussian union bound and nearest-projector fitting ensure all angle errors are at most $c/\sqrt H$ with failure below $.002$, for a sufficiently small fixed $c$. Measure each selected cycle lap aligned to the estimates $C\log(2M)$ times. Its absolute mean is bounded below by a positive constant. Recover all signs with failure below $.002$ and solve the binary system for edge signs. Each walk through $H$ has parity spanned by the selected cycles. Its sign is correct and the tensor argument of Lemma~\ref{le:angle}, allowing repeated vectors, gives absolute product error at most $c$. Sum the walk weights. Both batches fit the stated cost since $q\le M$.

When the endpoints are unknown, append all coordinate incidence tests to the first batch, and all coordinate triple tests if triangles are allowed. At fixed $r$ the norm gaps are constants. Repeating each test $C_r\log(2M)$ times recovers all incidences and triangle triples with failure below $.002$. The new bound follows.
\end{proof}

For a known graph a fixed design can measure all $r^{d_i}$ coordinate laps on each selected cycle and contract with the fitted lines afterward. Assign cycle $i$ error probability $.002 w_i/W$ with $w_i=d_i r^{d_i}$, $W=\sum_i w_i$. This gives cost
\[
 O_r\left(MH\log(2M)+\sum_i w_i\log(2W/w_i)\right)
\]
with an empty sum on forests. The remaining reliability factor for general overlapping cycles is open. Odd girth alone misses the cost of an isolated even cycle. A long chordless odd rim can also be a sum of short cycles. Add a central vertex and a separate two-edge spoke to each vertex of an odd rim of length at least seven. Each rim edge with its two spokes forms a five-cycle. The five-cycles are independent by their private edges and span by dimension.

\subsection{Why an unrestricted triangle changes the answer}
Without \eqref{eq:contractgraph}, even one triangle in a known connected graph permits polynomial-cost fixed experiments. This rules out a universal exponential lower bound in a longest independent cycle length under the original token norm alone.

\begin{proposition}
For a known connected graph containing a triangle, fixed $r$, unrestricted training lengths and only the original Euclidean token bound, a fixed design achieves the through-$H$ target with $O_r(M(M\log(2M)+H))$ input vectors.
\end{proposition}
\begin{proof}
Root the graph at a triangle vertex $o$. Test all triples of directions from a sufficiently fine fixed sphere net, giving the three triangle blocks norm $1/\sqrt3$. For some choice the absolute edge weights are arbitrarily close to $1/\sqrt3$. Vertex switching and a possible global minus make the three weights positive. The limiting positive triangle has simple largest eigenvalue $2/\sqrt3>1$ with nonzero root component. Hence for some net choice of matrix $D$ we have $(D^{2j})_{oo}\ge c\rho^{2j}$ with $\rho>1$, while all such even powers are positive semidefinite.

Draw one independent uniform direction $v_e$ per edge before observing data. With probability at least $.999$ all absolute projections exceed $\gamma=c(r)/M$, by the bounded coordinate density near zero. Use these directions on all paths and laps. For each edge choose a shortest path to its nearer endpoint, with ordered matrix product $P$. For each triangle choice measure the words
\[
 D^{2j}P[e,e_a][e,e_b]P^\top
\]
over all coordinate pairs. The matrix of means is $u_eu_e^\top$ times $\tfrac12\tr(D^{2j}P S_e^2 P^\top)\ge0$. For a nonempty path the middle factor projects onto the root times the product of squared path amplitudes. For the empty path $S_e^2$ contains the root. Thus some coefficient is at least $c\rho^{2j}\gamma^{2M}/2$. For each basis cycle use a shortest path to the cycle and replace the two central tokens by its ordered lap starting at the arrival vertex. The lap product is the start projection times the signed product of amplitudes. Every nonzero mean has that sign and some magnitude is at least $c\rho^{2j}\gamma^{3M}/2$.

All $O_r(M)$ Gaussian deviations are at most $C_r\sqrt{\log(2M)}$ with probability at least $.999$. For a desired error $\zeta<\gamma/10$, choose $j=\lceil C_r(M\log(2M)+\log(1/\zeta))\rceil$ to make the informative magnitudes larger than $C'_r\sqrt{\log(2M)}/\zeta$. Select the largest observed trace of the arrays for each line, normalize by trace and fit a projector. The perturbation in each normalized entry is $O_r(\sqrt{\log(2M)})$ divided by the informative magnitude. This gives oriented vector error at most $\zeta$ for sufficiently large $C'_r$. The largest absolute observation for each cycle recovers its sign relative to these lines. Propagate signs on a spanning tree.

After switching, each token matrix has norm at most $\sqrt2$ and its perturbation norm at most $\sqrt2\zeta$. Telescoping gives prediction error at most $|V(G)|H2^{H/2}\zeta/2$. Take $\zeta=\min\{\gamma/20,1/(10|V(G)|H2^{H/2})\}$. This gives the stated cost. The construction uses large dynamic range and strictly additive terminal noise.
\end{proof}

\section{Prior work and scope}

\smallhead{What the construction uses.}
Cycle signs and vertex switching are classical~\cite{zas}. Weighted automata and recurrent networks already share matrix-product representations~\cite{wfa}. Traces of products are standard tools for recovering relational information~\cite{rel}. Our local observations are instances of noisy phase retrieval~\cite{phase}. A mixed pair also follows by polarizing two squared correlations. Learning a high-order response from lower-order observations has important precedents in polynomial bandits~\cite{poly} and in the masked-parity example for statistical queries~\cite{mask}. We claim no novelty for the existence of a sign ambiguity or for using easy queries to guide hard ones.

\smallhead{What the comparison controls.}
Exponential advantages from adaptive measurements are established in shadow tomography~\cite{shadow} and structured Pauli tomography~\cite{pauli}. Their measurements and target errors differ from the classical scalar oracle studied here. Limited-round sparse recovery~\cite{sparse} constrains when a design may change. Our two-batch experiment already has the optimal unrestricted order. We instead measure how many schedules earlier observations can select. Random codebooks, feedback quantization on spaces of lines and large deviations for lossy coding have a long history~\cite{mimo,dai,joint,dembo}. Our cost includes every probe paid for within a group. The lower bound applies to all real input words of all lengths by first controlling the moments of an entire schedule. The matching low-rate scheme can spend measurements on alternatives whose indices it cannot communicate.

\smallhead{What would change the answer.}
For independent rotationally invariant test tokens the zero predictor can perform well. In fact independent uniform edge directions already imply mean square at most $r^{-k}$ on any fixed odd word. If the test distribution is invariant under independent rotations on each block applied consistently to the whole word, averaging over these rotations gives that bound for every fixed teacher. Our separation concerns a learner that must answer subsequent questions chosen freely, including inputs aligned to the teacher.

Normalizing by $1/k$ instead of $1/2$ makes every response at most $2/k$, trivializing fixed absolute accuracy. The comparison assumes access to linearly addressable input blocks and independent terminal noise, without hidden-state readings. It establishes a statistical cost for learning a specified recurrent system. Whether a network trained without these structural assumptions can discover the experiments or benefit on natural sequences remains open.

\smallhead{Reproduction.}
The companion archive includes the source, prior-art screens, proofs for related variants and the numerical protocol. A separate note in the archive replaces the random pattern by a deterministic greedy covering with linear selection cost asymptotically under real arithmetic and random-access indexing. Its tables can be impractical at finite sizes. The endpoint and algebra tests ran on CPU with Python 3.12 and NumPy 2.3.5. The scripts generate their own inputs.

\end{document}